\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Heisenberg group and Banach spaces of cotype 2},
            pdfauthor={Yutong Zhang and Yaoran Yang}}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cH}{\mathbb H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bv}{\mathrm{BV}}
\newcommand{\ord}{\preccurlyeq}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\spt}{supp}
\DeclareMathOperator{\diam}{diam}

\title[The Heisenberg group and cotype 2]{The Heisenberg group and\\ Banach spaces of cotype 2}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\date{}

\begin{document}
\begin{abstract}
Every finite-dimensional Carnot group with its Carnot--Carath\'eodory
distance admits a bi-Lipschitz embedding into a separable real Banach
space of Rademacher cotype \(2\). For the discrete Heisenberg group with
its word metric, the target can also be chosen reflexive. This disproves
the finite-cotype characterization suggested by Naor and Young after
Question~13 in \emph{Vertical perimeter versus horizontal perimeter}.
We embed finite subsets by point evaluation on finite-dimensional
coefficient spaces. Truncating Rademacher sums gives a uniform bound
on the cotype \(2\) constants of their duals. We also characterize
nonembeddability of the discrete Heisenberg group in terms of integer
shifts of curves in the target space.
\end{abstract}
\maketitle

\section*{Introduction}

Which Banach spaces admit a bi-Lipschitz embedding of the discrete
Heisenberg group \(\cH^3_{\Z}\)? Naor and Young \cite[p.~184, Question~13]{NY}
asked for an intrinsic description of the class \(\cF_{\cH}\) of spaces
that exclude such an embedding. They suggested that \(\cF_{\cH}\) might
consist precisely of the spaces of finite cotype. We give a counterexample
at cotype \(2\).

\begin{theorem}\label{thm:main}
Let \(G\) be a finite-dimensional Carnot group with Carnot--Carath\'eodory
distance \(d\). There are a separable real Banach space \(X_G\) of
cotype \(2\), a map \(f:G\to X_G\), and constants \(0<c\le C<\infty\)
such that
\[
 c\,d(x,y)\le\norm{f(x)-f(y)}\le C\,d(x,y)\qquad(x,y\in G).
\]
The discrete Heisenberg group with its word metric admits a bi-Lipschitz
embedding into a separable reflexive real Banach space of cotype \(2\).
\end{theorem}

Throughout, cotype means Rademacher cotype. A Banach space \(X\) has
cotype \(q\), where \(0<q<\infty\), if some \(M<\infty\) satisfies
\[
 \left(\sum_i\norm{u_i}^q\right)^{1/q}
 \le M\left(\E\norm{\sum_i\eps_i u_i}^2\right)^{1/2}
\]
for every finite family in \(X\), where the \(\eps_i\) are independent
symmetric signs. If \(X\ne\{0\}\), taking \(n\) copies of a nonzero
vector gives \(n^{1/q}\le M\sqrt n\), so \(q\ge2\).
Hilbert spaces have cotype \(2\) and belong to \(\cF_{\cH}\)
by \cite[Theorem~1.1]{ANT}. Thus even among reflexive spaces of cotype
\(2\), both possibilities occur.

For each finite \(F\subset G\) we construct a space \(Y=Y_F\) of
coefficients of smooth functions on \(G\). Point evaluation embeds \(F\)
into \(Y^*\) with uniformly bounded distortion. The main issue is to bound
the cotype constants of these duals independently of \(F\). By duality
it suffices to approximate prescribed first Rademacher coefficients by
those of a uniformly bounded \(Y\)-valued function. We obtain this
function by truncating a Rademacher sum. The truncation uses partial
sums in a type \(2\) interpolation space and a local weighted
\(\ell_2\)-norm of the coefficients. Sections~4--10 give the estimates.
Sections~11 and~12 prove Theorem~\ref{thm:main}. In Sections~13 and~14
we give a criterion for membership in \(\cF_{\cH}\) in terms of curves
in \(X\).

\section{A space of type 2 with the summing basis}

Let \(V\) consist of all real null sequences of bounded variation, with
\[
 \norm z_V=\sum_{j\ge1}|z_j-z_{j+1}|.
\]
Since \(\norm z_\infty\le\norm z_V\), this norm is equivalent to the
usual norm \(|z_1|+\norm z_V\) on \(v_1^0\). Set
\[
 Z=(V,c_0)_{2/3,3},\qquad
 \norm z_Z^3=\int_0^\infty [t^{-2/3}K(t,z)]^3\,\frac{\dd t}{t},
\]
where \(K(t,z)=\inf_{z=a+b}(\norm a_V+t\norm b_\infty)\).
The type theorem of Pisier and Xu \cite{PX}, in the form stated in
\cite[Example~2.13]{AAW}, applies to \((v_1^0,c_0)_{\theta,q}\) for
\(2<(1-\theta)^{-1}\le q<\infty\). Here \((1-\theta)^{-1}=q=3\).
Equivalent norms on \(V\) give equivalent interpolation norms. Hence
\begin{equation}\label{eq:type}
 \left(\E\norm{\sum_i\eps_i z^{(i)}}_Z^2\right)^{1/2}
 \le C\left(\sum_i\norm{z^{(i)}}_Z^2\right)^{1/2}.
\end{equation}

Write \(s_j=\sum_{k=1}^j e_k\), where \(e_k\) is the \(k\)th unit vector.
The bounds
\[
 K(t,s_j)\le\min(1,t),\qquad
 K(t,z)\ge\min(1,t)\norm z_\infty
\]
give \(\sup_j\norm{s_j}_Z<\infty\) and \(\ell\in Z^*\), where
\(\ell(z)=z_1\). In particular, \(\ell(s_j)=1\) for every \(j\).

For a finite interval \(I\) of positive integers, put
\(Q_I z=\sum_{j\in I}(z_j-z_{j+1})s_j\), with \(Q_\varnothing=0\).
For pairwise disjoint intervals \(I_1,\ldots,I_N\), taking differences
in \(V\) and telescoping in \(c_0\) give
\[
 \sum_\nu\norm{Q_{I_\nu}a}_V\le\norm a_V,\qquad
 \max_\nu\norm{Q_{I_\nu}b}_\infty\le2\norm b_\infty .
\]
Apply the triangle inequality in \(\ell_3^N\) to any decomposition
\(z=a+b\) and take the infimum. Then
\[
 \left(\sum_\nu K(t,Q_{I_\nu}z)^3\right)^{1/3}
 \le K(2N^{1/3}t,z).
\]
Changing variables in the interpolation integral yields
\begin{equation}\label{eq:blocks}
 \left(\sum_\nu\norm{Q_{I_\nu}z}_Z^3\right)^{1/3}
 \le C N^{2/9}\norm z_Z .
\end{equation}
The partial sum projections \(Q_{[1,j]}\) converge strongly to the
identity on \(c_0\), since the sup norm of the remainder is
\(\sup_{k>j}|z_k|\). Thus for \(z\in Z\subset c_0\),
\(K(t,z-Q_{[1,j]}z)\to0\) for fixed \(t\), and the endpoint estimates
above bound this quantity by \(3K(t,z)\). Dominated convergence
proves that \((s_j)\) is a Schauder basis of \(Z\).

We use the same projections coordinatewise on \(E=\ell_2^h(Z)\), where
\(h\) is the dimension of the first layer of \(G\).
Equation~\eqref{eq:type} passes to \(E\) by summing squares, and
\eqref{eq:blocks} by the mixed-norm inequality
\(\norm{\cdot}_{\ell_3(\ell_2)}\le\norm{\cdot}_{\ell_2(\ell_3)}\).
The positive constants \(c,C\) may change from line to line. They may
depend on \(G\), its horizontal inner product and the fixed cutoff
functions, but are independent of the finite set, the number of scales
and the number of signs.

\section{A coefficient space on a Carnot group}

A Carnot group \(G\) is a connected, simply connected nilpotent Lie
group whose Lie algebra has a stratification
\(\mathfrak g=V_1\oplus\cdots\oplus V_s\) with
\([V_1,V_j]=V_{j+1}\) and \(V_{s+1}=0\). Left translation of an
orthonormal basis of \(V_1\) gives horizontal vector fields
\(X_1,\dots,X_h\). Write \(\nabla_H=(X_1,\ldots,X_h)\).
The distance \(d\) is the infimum of the lengths of horizontal curves.
The dilations \(\delta_R\) act by \(R^j\) on \(V_j\) and multiply
distances by \(R\). This distance induces the manifold topology
\cite[Section~3.3]{LD}. Thus closed balls are compact, first for
small radii by local compactness and then for all radii by dilation.
A ball of radius \(r\) has Haar measure \(\kappa r^Q\), where
\(Q=\sum_j j\dim V_j\), by the Jacobian of \(\delta_r\).

Let \(F\subset G\) be finite with at least two points. Take
\(R_1=\diam(F)/2\) and \(R_j=R_1 100^{1-j}\) for \(1\le j\le J\),
stopping when \(R_J\) is at most half the smallest nonzero distance
in \(F\). For each such distance \(D\), the first \(j\) with
\(R_j\le D/2\) satisfies \(D/200\le R_j\le D/2\).
Choose a maximal \(R_j/10\)-separated set \(A_j\subset F\).
The nodes are the pairs \(t=(j,a)\) with \(a\in A_j\), and we write
\(j_t=j,\ R_t=R_j,\ a_t=a\). Denote their set by \(\cT\).
By packing disjoint open balls of radius \(R_j/20\), each ball of
radius \(L R_j\) contains at most \(C(G,L)\) centers at level \(j\).

Choose \(\phi\in C_c^\infty(B(e,1))\) equal to \(1\) on
\(\overline B(e,1/10)\), and set
\[
 \phi_t(x)=R_t\phi(\delta_{1/R_t}(a_t^{-1}x)),\qquad
 g_t(x)=\nabla_H\phi_t(x)\in\R^h .
\]
Horizontal derivatives of orders one and two scale here by \(1\) and
\(R_t^{-1}\), respectively. Integrating along horizontal curves gives
\begin{equation}\label{eq:bump}
 \norm{g_t}_\infty\le C,\qquad \Lip(g_t)\le C/R_t,\qquad
 \spt g_t\subseteq\overline B(a_t,R_t).
\end{equation}
Fix a nonincreasing Lipschitz function \(\psi:[0,\infty)\to[0,1]\)
equal to \(1\) on \([0,16]\) and \(0\) on \([17,\infty)\).
For \(b=(b_t)_{t\in\cT}\in\R^{\cT}\) let
\[
 G_x b=\sum_t b_t\,s_{j_t}\otimes g_t(x),\qquad
 C_x(b)^2=\sum_t\psi_x(t)b_t^2,
\]
where \(s\otimes v=(v_1s,\ldots,v_hs)\in E\) and
\(\psi_x(t)=\psi(d(x,a_t)/R_t)\). Define \(Y=Y_F\) by
equipping \(\R^{\cT}\) with the norm
\begin{equation}\label{eq:Y}
 \norm b_Y=\sup_{x\in G}\max\{\norm{G_x b}_E,C_x(b)\}.
\end{equation}
This is finite by \eqref{eq:bump}, and \(C_{a_t}(b)\ge|b_t|\) for
every \(t\).

\section{Evaluation functionals and duality}

For \(x\in G\) let \(f_F(x)\in Y^*\) be given by
\(f_F(x)(b)=\sum_t b_t\phi_t(x)\). The horizontal gradient of this
scalar function of \(x\) is obtained by applying \(\ell\) to each
coordinate of \(G_x b\). Thus \eqref{eq:Y} and integration along
horizontal curves give
\[
 \norm{f_F(x)-f_F(y)}_{Y^*}\le C d(x,y).
\]
If \(x,y\in F\) and \(D=d(x,y)>0\), choose \(j\) as in Section~2 and
\(a\in A_j\) with \(d(x,a)\le R_j/10\). Then \(d(y,a)>R_j\), so for
\(t=(j,a)\) we have \(\phi_t(x)-\phi_t(y)=R_j\). Since the coordinate
vector \(e_t\) has \(Y\)-norm at most \(C\) by \eqref{eq:bump}, the
dual norm of the difference is at least \(cD\).

\begin{proposition}\label{prop:rad}
Let \(b^1,\ldots,b^n\in Y\), with \(\alpha_i=\norm{b^i}_Y\) and
\(\sum_i\alpha_i^2=1\). There is a function
\(B:\{-1,1\}^n\to Y\) such that
\begin{equation}\label{eq:goal}
 \sup_{\eps}\norm{B(\eps)}_Y\le K,\qquad
 \norm{b^i-\E(\eps_i B)}_Y\le\tfrac12\alpha_i
 \quad(1\le i\le n),
\end{equation}
where \(K\) is independent of \(F,n\) and the family \((b^i)\).
\end{proposition}

To deduce cotype \(2\) for \(Y^*\), let \(u_i\in Y^*\) and
\(S=(\sum_i\norm{u_i}^2)^{1/2}>0\). Put \(\alpha_i=\norm{u_i}/S\).
By finite dimensionality we can choose \(b^i\) of norm \(\alpha_i\)
with \(u_i(b^i)=\alpha_i\norm{u_i}\), taking \(b^i=0\) if \(u_i=0\).
Then \eqref{eq:goal} gives
\[
 \frac{S}{2}\le\sum_i u_i\big(\E(\eps_i B)\big)
 =\E\left\langle\sum_i\eps_i u_i,B\right\rangle
 \le K\,\E\norm{\sum_i\eps_i u_i}_{Y^*}.
\]
In particular the cotype constant is at most \(2K\).

Fix the family in Proposition~\ref{prop:rad} and put
\(b=\sum_i\eps_i b^i\). For fixed \(x\), type \(2\) controls
\(\E\norm{G_x b}_E^2\), but the norm in \eqref{eq:Y} involves a supremum
over \(x\). We construct multipliers \(m_t(b)\in[0,1]\) so that
\(B_t=m_t(b)b_t\) is bounded in \(Y\) for every choice of signs.
To estimate its first Rademacher coefficients, we will bound the
variation of the multipliers when a single sign changes.

\section{Local partial sums and a family of trees}

Set \(P_t=Q_{[1,j_t-1]}G_{a_t}:Y\to E\). This operator retains the
levels coarser than \(j_t\) at the center \(a_t\), and
\(\norm{P_t}\le C\) by \eqref{eq:blocks}. On the nodes define the
pseudometric
\[
 \rho(u,v)=\left(\sum_i\norm{(P_u-P_v)b^i}_E^2\right)^{1/2}.
\]
It depends only on the prescribed vectors, before any signs are chosen.

At each level color the centers so that distinct centers of the same
color are more than \(100R_j\) apart. The packing bound in Section~2
and greedy coloring give a common finite set of colors of cardinality
bounded in terms of \(G\). For each color separately, construct a forest
from finer to coarser levels. At level \(j\) make each current root
whose center lies within \(10R_j\) of a new node a child of that node.
Separation gives at most one such parent.

Let \(U_t\) be the union of \(\overline B(a_s,4R_s)\) over \(t\) and all
its descendants. Induction gives
\begin{equation}\label{eq:tree}
 \overline B(a_t,4R_t)\subseteq U_t\subseteq\overline B(a_t,11R_t),
\end{equation}
since a child's radius is at most \(R_t/100\) and \(10+11/100<11\).
At every stage, the sets corresponding to current roots are pairwise
disjoint. Indeed, new roots are separated by the coloring and
\eqref{eq:tree}. Any old root \(s\) left unattached has
\(d(a_s,a_t)>10R_t\) for each new root \(t\). Thus \(U_s\) misses
\(\overline B(a_t,4R_t)\), and by induction it also misses all sets
attached to \(t\). It follows that incomparable nodes of one color have
disjoint sets. In particular, for fixed \(x\) the nodes of that color
with \(x\in U_t\) lie on a single branch.

If \(x\in U_t\) and \(j=j_t\), then for every \(v\in Y\),
\begin{equation}\label{eq:compare}
 \norm{P_t v-Q_{[1,j-1]}G_x v}_E
 \le C\sum_{k<j}100^{k-j}
       \left(\sum_{\substack{j_s=k\\d(a_s,x)\le 2R_k}}v_s^2\right)^{1/2}.
\end{equation}
Indeed, if \(j_s=k<j\) and \(g_s\) is nonzero at either point, then
\(d(a_s,x)\le R_k+11R_j<2R_k\). By \eqref{eq:bump},
\(\norm{g_s(a_t)-g_s(x)}_2\le C R_j/R_k\). There is a uniformly bounded number of
such \(s\) per level, and \(\sup_k\norm{s_k}_Z<\infty\).

\section{Counting jumps of the partial sums}

\begin{lemma}\label{lem:jumps}
Fix \(x\) and a color. List the nodes of that color with \(x\in U_t\)
in order of increasing \(j_t\). In any subsequence of this list, at most
\(C\delta^{-9}\) consecutive pairs \((t,v)\) satisfy
\(\rho(t,v)>\delta\), for \(0<\delta\le1\).
\end{lemma}

\begin{proof}
For nodes of the subsequence put
\[
 \eta_t^2=\sum_i\norm{P_tb^i-Q_{[1,j_t-1]}G_xb^i}_E^2.
\]
Their levels are distinct. For each \(i\), the right side of
\eqref{eq:compare} with \(v=b^i\) is a convolution in the level
index with the summable kernel \((100^{-r})_{r\ge1}\), up to a constant.
Young's inequality and \(\psi=1\) on \([0,2]\) give
\[
 \sum_t\eta_t^2\le C\sum_i\sum_{s:\,d(a_s,x)\le2R_s}|b_s^i|^2
 \le C\sum_i C_x(b^i)^2\le C.
\]
Each node belongs to at most two consecutive pairs, so at most
\(C\delta^{-2}\) pairs have an endpoint with \(\eta_t>\delta/4\).

For the remaining jumps larger than \(\delta\), the intervals
\([j_t,j_v-1]\) are pairwise disjoint. Denote them by \(I_1,\dots,I_N\).
The triangle inequality gives
\(\norm{(Q_{I_\nu}G_x b^i)_i}_{\ell_2(E)}\ge\delta/2\). Interchanging
the mixed norms as in Section~1 and using \eqref{eq:blocks}, we obtain
\[
 \begin{aligned}
 \tfrac{\delta}2 N^{1/3}
 &\le\left[\sum_\nu\left(\sum_i\norm{Q_{I_\nu}G_x b^i}_E^2\right)^{3/2}\right]^{1/3}\\
 &\le C N^{2/9}\left(\sum_i\norm{G_x b^i}_E^2\right)^{1/2}
 \le C N^{2/9}.
 \end{aligned}
\]
Thus \(N\le C\delta^{-9}\), as claimed.
\end{proof}

Choose an integer \(M\ge0\) with \(2^{-M}\) smaller than all positive
values of \(\rho\), taking \(M=0\) if there are none.
For each \(0\le m\le M\), mark nodes starting at the root of each tree.
Mark the root. For each subsequent node \(t\), let \(u\) be the last
marked ancestor on the path from the root to \(t\). Mark \(t\) if
\(\rho(t,u)>2^{-m}\). Let \(u_m(t)\) be the last marked node on
that path, possibly \(t\) itself.
Then \(\rho(t,u_m(t))\le2^{-m}\).

Put \(u_{-1}(t)=\varnothing,\ P_\varnothing=0\) and define
\[
 D_{m,t}=P_{u_m(t)}-P_{u_{m-1}(t)}.
\]
We also write \(D_l\) for this operator, with index
\(l=(m,u_m(t),u_{m-1}(t))\), counting identical triples only once.
Since \(\rho(t,u_M(t))=0\), telescoping gives
\[
 P_t v=\sum_{m=0}^M D_{m,t}v
 \qquad\big(v\in\operatorname{span}\{b^1,\ldots,b^n\}\big).
\]
For each index \(l\) of level \(m\),
\begin{equation}\label{eq:D}
 \norm{D_l}_{Y\to E}\le C,\qquad
 \left(\sum_i\norm{D_l b^i}_E^2\right)^{1/2}\le C\,2^{-m}.
\end{equation}
The uniform bound on \(P_t\) proves the first estimate and also the
second when \(m=0\). For \(m\ge1\) the left side of the second estimate is
\(\rho(u_m(t),u_{m-1}(t))\le2^{-m}+2^{1-m}\).

\section{Truncation across scales}

On all nodes, irrespective of color, write \(w\ord t\) if
\(R_w\ge R_t\) and \(d(a_w,a_t)\le4(R_w-R_t)\).
Transitivity follows from the triangle inequality. Antisymmetry
holds because a node is determined by its level and center. Let \(F_t\) collect all indices of
\(D_{m,w}\) with \(w\ord t\), including \(w=t\), and \(0\le m\le M\).

For fixed \(x\), order the nodes with \(d(x,a_t)\le R_t\) by increasing
\(j_t\), breaking ties arbitrarily. Denote this list by \(\cI_x\).
If \(t,v\in\cI_x\) and \(j_t<j_v\), then
\[
 d(a_t,a_v)\le R_t+R_v\le4(R_t-R_v),
 \qquad t\ord v,\qquad F_t\subseteq F_v.
\]
If \(t\in\cI_x\) and \(w\ord t\), then \(d(x,a_w)\le4R_w\). Hence
\(U_w\) and all its ancestors' sets contain \(x\). For each color
these nodes lie on one branch. Consecutive marked nodes along this
branch are separated in \(\rho\) by more than \(2^{-m}\) at precision
\(m\). Lemma~\ref{lem:jumps} bounds the number of distinct \(u_m(w)\)
per color by \(1+C2^{9m}\). Multiplying the counts at two successive
precisions and summing over colors gives
\[
 \cL_x=\bigcup_{t\in\cI_x}F_t,\qquad
 \#\{l\in\cL_x:l\text{ has level }m\}\le C2^{18m}.
\]
For \(m=0\) the last entry in the triple is always \(\varnothing\).

Fix a nonincreasing \(C^2\) function \(\chi:[0,\infty)\to[0,1]\)
equal to \(1\) on \([0,1]\) and \(0\) on \([2,\infty)\).
For \(T\ge1\) define
\begin{equation}\label{eq:trunc}
 \begin{aligned}
 w_{ts}&=\ind_{\{R_s\ge R_t\}}\,
      \psi\big((d(a_s,a_t)+4R_t)/R_s\big),\\
 A_t(b)&=\sum_s w_{ts} b_s^2,\qquad a_t^\circ(b)=\chi(A_t(b)/T^2),\\
 h_l(b)&=\chi\big(2^{m/2}\norm{D_l b}_E/T\big)
                    \quad(l\text{ of level }m),\\
 p_t(b)&=\prod_{l\in F_t}h_l(b),\qquad m_t(b)=a_t^\circ(b)p_t(b),\\
 B_t&=m_t(b)b_t.
 \end{aligned}
\end{equation}
For \(t\in\cI_x\) we have \(w_{ts}\le\psi_x(s)\).
If also \(v\in\cI_x\) and \(j_t<j_v\), then \(t\ord v\) implies
\[
 d(a_s,a_v)+4R_v\le d(a_s,a_t)+4R_t .
\]
Thus \(w_{ts}\le w_{vs}\) and \(A_t(b)\le A_v(b)\).
Since \(F_t\subseteq F_v\), each of \(a_t^\circ,p_t,m_t\) is
nonincreasing across distinct levels of \(\cI_x\). No monotonicity
within a level is needed.

\section{A uniform bound for the truncated sum}

For a scalar sequence \(v\) on a finite ordered list put
\[
 \norm v_{\bv}=\max_j|v_j|+\sum_j|v_{j+1}-v_j|,
\]
with value zero on the empty list. The norm is submultiplicative for
pointwise products. If \(v\) takes values in \([0,1]\) on \(\cI_x\)
and is monotone across distinct levels, then \(\norm v_{\bv}\le C\).
Indeed, the intervals from the minimum to the maximum of \(v\) on
each level have disjoint interiors. Since each level has bounded
cardinality, the sum of the variations within levels is bounded. All increments between levels have the
same sign, so the sum of their absolute values is at most one plus
the total variation within levels. In particular,
\(\norm{m(b)}_{\bv(\cI_x)}\le C\).

\subsection*{The coefficient estimate}
If \(m_t(b)>0\), then \(A_t(b)<2T^2\) and \(w_{tt}=1\).
Thus \(|B_t|\le\sqrt2 T\) for all \(t\).
For fixed \(x\), choose a finest node \(t\) with
\(d(a_t,x)\le17R_t\) and \(m_t(b)>0\). If there is none,
\(C_x(B)=0\). For \(R_s\ge R_t\) we have
\(d(a_s,a_t)+4R_t\le d(a_s,x)+21R_t\), so
\[
 \psi_x(s)|B_s|^2\le w_{ts}|b_s|^2+
       21\Lip(\psi)(R_t/R_s)|B_s|^2.
\]
Only nodes with \(R_s\ge R_t\) and \(d(a_s,x)\le17R_s\) can contribute
to \(C_x(B)^2\). Summing over these nodes, using the packing bound and
\(|B_s|\le\sqrt2 T\) in the second term, gives
\begin{equation}\label{eq:coeffbound}
 C_x(B)^2\le A_t(b)+CT^2\sum_{k\le j_t}100^{k-j_t}\le CT^2.
\end{equation}

\subsection*{The gradient estimate}
Now take the last \(t\in\cI_x\) with \(m_t(b)>0\). If there is none,
\(G_x B=0\). All indices of \(D_{m,t}\) belong to \(F_t\), so each
corresponding factor \(h_l(b)\) is positive. The decomposition in
Section~5 gives
\[
 \norm{P_t b}_E\le 2T\sum_{m\ge0}2^{-m/2}\le CT.
\]
For \(R_s\ge R_t\) and \(d(a_s,x)\le2R_s\),
\[
 d(a_s,a_t)+4R_t\le2R_s+5R_t\le7R_s,
\]
so \(w_{ts}=1\). By Cauchy--Schwarz, the right side of
\eqref{eq:compare} for \(v=b\) is at most
\(C A_t(b)^{1/2}\le CT\). It follows that
\(\norm{Q_{[1,j_t-1]}G_x b}_E\le CT\).

Projecting once more by \eqref{eq:blocks} gives the same bound for each
earlier sum of complete levels. If a partial sum ends within a level
at or before \(t\), every term from its last level has \(w_{ts}=1\)
and hence \(|b_s|\le A_t(b)^{1/2}\). There is a uniformly bounded number of such terms.
By \eqref{eq:bump}, all partial sums of \(G_x b\) up to \(t\) in
\(\cI_x\) have norm at most \(CT\). Abel summation with multiplier
\(m(b)\) now gives \(\norm{G_x B}_E\le CT\), since the later
multipliers vanish. Together with \eqref{eq:coeffbound} this proves
\begin{equation}\label{eq:uniform}
 \sup_\eps\norm{B(\eps)}_Y\le CT.
\end{equation}

\section{Local tail bounds and a change of sign}

Write \(\eps^{(i)}\) for \(\eps\) with its \(i\)th sign reversed, and
\(b'=b(\eps^{(i)})=b-2\eps_i b^i\). The same trees, representatives
and operators are used for both sums. We write \(o_T(1)\) for quantities
tending to zero as \(T\to\infty\), uniformly in \(F\), the normalized
family, \(x\) and \(i\).

For vectors \(v_j\) in a space of type \(2\) with bounded type constant,
put \(\sigma^2=\sum_j\norm{v_j}^2\) and \(H=\norm{\sum_j\eps_j v_j}\).
Then
\[
 \Prb\{H>u\sigma\}\le C e^{-cu^2}\qquad(u\ge0).
\]
Indeed, suppose \(\sigma>0\), the other case being immediate.
Type \(2\) gives \(\E H\le C\sigma\). Let
\(M_j=\E(H\mid\eps_1,\dots,\eps_j)\), with \(M_0=\E H\).
Given the first \(j-1\) signs, \(M_j-M_{j-1}\) takes the two values
\(\pm a_j\) with equal probability, where \(|a_j|\le\norm{v_j}\)
because changing \(\eps_j\) alters \(H\) by at most \(2\norm{v_j}\).
Iterating the conditional bound from \(\cosh u\le e^{u^2/2}\) gives
\(\E e^{\lambda(H-\E H)}\le e^{\lambda^2\sigma^2/2}\).
The tail bound follows by Markov's inequality and optimization over
\(\lambda>0\).

Apply this estimate to \(G_x b\) in \(E\) and to
\((\sqrt{\psi_x(s)}\,b_s)_s\) in \(\ell_2\).
In each case \(\sigma\le1\) by \eqref{eq:Y} and the normalization.
Thus \(\norm{G_x b}_E\) and \(C_x(b)\) have uniformly bounded moments
of every fixed positive order. For each index \(l\) at level \(m\),
\eqref{eq:D} gives
\[
 \Prb\{h_l(b)\ne1\}\le\Prb\{\norm{D_l b}_E>T2^{-m/2}\}
 \le C\exp(-cT^2 2^m).
\]
Set \(E_x=\{C_x(b)>T\}\cup\bigcup_{l\in\cL_x}\{h_l(b)\ne1\}\).
The count in Section~6 yields
\[
 \Prb(E_x)\le C e^{-cT^2}
 +C\sum_{m\ge0}2^{18m} e^{-cT^2 2^m}\le C'e^{-c'T^2}.
\]
Here and below one can split the exponential into two equal factors
and sum one of them with \(T=1\).
As \(A_t(b)\le C_x(b)^2\) on \(\cI_x\), all multipliers on that list
equal \(1\) off \(E_x\). The variation bound of Section~7 gives
\begin{equation}\label{eq:rare}
 \left(\E\norm{1-m(b)}_{\bv(\cI_x)}^2\right)^{1/2}=o_T(1).
\end{equation}

The operator norm estimate in \eqref{eq:D} and the Lipschitz bound on
\(\chi\) imply
\[
 |h_l(b)-h_l(b')|\le C2^{m/2}\alpha_i/T.
\]
The difference vanishes unless \(h_l(b)\ne1\) or \(h_l(b')\ne1\).
Since \(b,b'\) have the same distribution, decreasing \(c\) gives
\[
 \norm{h_l(b)-h_l(b')}_{L^2}\le
 C2^{m/2}(\alpha_i/T)e^{-cT^2 2^m}.
\]

\section{Variation of the difference of two multipliers}

Fix \(x\) and take all variation norms on \(\cI_x\). We prove
\begin{equation}\label{eq:var}
 \left(\E\norm{m(b)-m(b')}_{\bv}^2\right)^{1/2}
                 \le o_T(1)\alpha_i .
\end{equation}

\subsection*{The product of the cutoff factors}
Fix a total order on \(\cL_x\) and telescope \(p_t(b)-p_t(b')\) in
that order. The summand for \(l\) is \(h_l(b)-h_l(b')\) times
\[
 \ind_{\{l\in F_t\}}
 \prod_{\substack{v\in F_t\\v<l}} h_v(b)
 \prod_{\substack{v\in F_t\\v>l}} h_v(b').
\]
Across distinct levels the indicator is nondecreasing and each product
is nonincreasing. As a function of \(t\), this expression therefore has
variation norm at most \(C\) by Section~7. The single-factor estimate
and the triangle inequality in \(L^2\) give
\[
 \left(\E\norm{p(b)-p(b')}_{\bv}^2\right)^{1/2}
 \le C\frac{\alpha_i}T\sum_{m\ge0}2^{18m+m/2}e^{-cT^2 2^m}
 =o_T(1)\alpha_i .
\]

\subsection*{The quadratic cutoff}
Put \(U=C_x(b)+C_x(b')\). By Section~6, the weights \(w_{ts}\) are
nondecreasing across distinct levels of \(t\) and bounded by \(\psi_x(s)\).
Thus \(\norm{(w_{ts})_t}_{\bv}\le C\psi_x(s)\). Write
\(A=A(b)\) and \(A'=A(b')\).
Since \(b_s^2-(b_s')^2=2\eps_i b^i_s(b_s+b_s')\), weighted
Cauchy--Schwarz gives
\[
 \norm A_{\bv}+\norm{A'}_{\bv}\le CU^2,\qquad
 \norm{A-A'}_{\bv}\le C C_x(b^i)U\le C\alpha_i U .
\]
Integrating coordinatewise, we have
\[
 a^\circ(b)-a^\circ(b')
 =\frac{A-A'}{T^2}\int_0^1
       \chi'\big((vA+(1-v)A')/T^2\big)\,\dd v .
\]
The integral has variation norm at most \(C(1+U^2/T^2)\) since
\(\chi'\) and \(\chi''\) are bounded. Hence the variation norm of the
difference is at most \(C\alpha_i U(1+U^2/T^2)/T^2\).
Section~8 gives \(\E U^6\le C\), so
\[
 \left(\E\norm{a^\circ(b)-a^\circ(b')}_{\bv}^2\right)^{1/2}
 \le C\alpha_i/T^2.
\]
Expanding the difference of the two products \(m=a^\circ p\) and
using the uniform variation bounds for both factors proves \eqref{eq:var}.

\section{Approximation of the first Rademacher coefficients}

\begin{proof}[Proof of Proposition~\ref{prop:rad}]
Let \(e^i=b^i-\E(\eps_i B)\). Reversing the \(i\)th sign preserves
the uniform distribution, and \(\E(\eps_i b)=b^i\). Thus, with
coordinatewise multiplication,
\begin{equation}\label{eq:flip}
 \begin{aligned}
 e^i
 &=\tfrac12\E\left[\eps_i\big((1-m(b))b-(1-m(b'))b'\big)\right]\\
 &=\E\left[(1-m(b))b^i+
      \tfrac{\eps_i}2\big(m(b')-m(b)\big)b'\right].
 \end{aligned}
\end{equation}

For \(v\in Y\), take partial sums of \(G_x v\) in the order of
\(\cI_x\). The sums over complete initial levels are bounded by
\(C\norm{G_x v}_E\) by \eqref{eq:blocks}. The contribution of a partial
level is bounded by \(CC_x(v)\) by \eqref{eq:bump}, the packing bound
and \(\psi_x(s)=1\) on \(\cI_x\). Abel summation therefore gives, for
any scalar multiplier \(\gamma\),
\[
 \norm{G_x(\gamma v)}_E\le
 C\norm{\gamma}_{\bv(\cI_x)}\big(\norm{G_x v}_E+C_x(v)\big).
\]
For the first term of \eqref{eq:flip}, use \eqref{eq:rare} and
\(\norm{b^i}_Y=\alpha_i\). For the second, use \eqref{eq:var},
Cauchy--Schwarz and
\(\E(\norm{G_x b'}_E+C_x(b'))^2\le C\), since \(b'\) has the same
law as \(b\). We obtain \(\norm{G_x e^i}_E\le o_T(1)\alpha_i\).

For each coordinate \(t\), take \(x=a_t\), so that \(t\in\cI_{a_t}\).
Apply \eqref{eq:rare} and \eqref{eq:var} at that point to the multipliers
in \eqref{eq:flip}. Since \(\E|b_t'|^2=\sum_j|b_t^j|^2\), we get
\[
 |e^i_t|\le o_T(1)\left(|b^i_t|+\alpha_i
                                  \Big(\sum_j |b^j_t|^2\Big)^{1/2}\right).
\]
This is a deterministic estimate uniform in \(t\). Taking the weighted
\(\ell_2\)-norm at an arbitrary \(x\) now gives
\[
 C_x(e^i)\le o_T(1)\left(C_x(b^i)+\alpha_i
                    \Big(\sum_j C_x(b^j)^2\Big)^{1/2}\right)
            \le o_T(1)\alpha_i .
\]
Taking the supremum over \(x\) in the two estimates yields
\(\norm{e^i}_Y\le o_T(1)\alpha_i\). Fix \(T\) large enough that the
factor is at most \(1/2\). Equation~\eqref{eq:uniform} gives
\eqref{eq:goal} with \(K=CT\).
\end{proof}

\section{Passing from finite subsets to the whole group}

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm:main}]
By Section~3 and Proposition~\ref{prop:rad}, each finite set \(F\subset G\)
with at least two points admits a map \(f_F:F\to X_F=Y_F^*\) satisfying
\[
 c\,d(x,y)\le\norm{f_F(x)-f_F(y)}_{X_F}\le C\,d(x,y)
 \quad(x,y\in F).
\]
Both constants and an upper bound \(M\) on the cotype \(2\) constants
of \(X_F\) are independent of \(F\).

The trivial group embeds into \(\R\). Otherwise, choose a countable
dense set \(\{x_0,x_1,\ldots\}\) of distinct points of \(G\).
Set \(F_n=\{x_0,\ldots,x_n\}\) and translate each map so that
\(f_{F_n}(x_0)=0\). For a finitely supported real sequence
\(a=(a_j)_{j\ge1}\) put
\[
 L_n(a)=\sum_{j=1}^n a_j f_{F_n}(x_j),\qquad
 \norm{L_n(a)}\le C\sum_j |a_j|d(x_j,x_0).
\]
By a diagonal argument there is a subsequence \(n_\nu\) along which
these norms converge for all finitely supported rational sequences.
The same estimate applied to differences gives convergence for all
\(a\in c_{00}(\R)\) by rational approximation on each finite support.
Thus \(p(a)=\lim_\nu\norm{L_{n_\nu}(a)}\) is a seminorm.
Let \(X_G\) be the completion of \(c_{00}(\R)/\ker p\). The images
of the rational sequences form a countable dense set.

For any finite family \(a^1,\ldots,a^k\), apply cotype to the vectors
\(L_{n_\nu}(a^i)\) and pass to the limit in all \(2^k\) sign sums.
This gives
\[
 \sum_i p(a^i)^2\le M^2\E\,p\Big(\sum_i\eps_i a^i\Big)^2.
\]
By density, \(X_G\) has cotype \(2\). Map \(x_0\) to \(0\) and \(x_j\)
to the class of \(e_j\) for \(j\ge1\). The distance estimates pass to
the limit for each pair. The resulting map extends by completeness
to \(G\) with the same bounds.
\end{proof}

\begin{corollary}
The metric space \((G,d)\) of Theorem~\ref{thm:main} has metric
cotype \(2\) in the sense of \cite[Definition~1.1]{MN}.
\end{corollary}
\begin{proof}
By \cite[Theorem~1.2]{MN}, \(X_G\) has metric cotype \(2\).
Composing each test map with \(f\) in the metric cotype inequality
multiplies the constant by at most \(C/c\).
\end{proof}

\section{A reflexive target for the discrete Heisenberg group}

Use coordinates on the real Heisenberg group with product
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy').
\]
Take the left-invariant vector fields \(\partial_x,\partial_y+x\partial_z\)
to be an orthonormal horizontal frame. On the integer subgroup
\(\cH^3_{\Z}\) let \(d_W\) be the word metric for \(a=(1,0,0)\),
\(b=(0,1,0)\) and their inverses. For \(g=(x,y,z)\in\cH^3_{\Z}\),
\begin{equation}\label{eq:word}
 d(e,g)\asymp d_W(e,g)\asymp |x|+|y|+\sqrt{|z|}.
\end{equation}
Indeed, a horizontal curve of length \(L\) from \(e\) to \(g\) satisfies
\(|x|,|y|\le L\) and \(|z|=|\int x\,\dd y|\le L^2\). Each word path
extends along horizontal segments, so \(d\le d_W\).
Conversely, the word \(b^y a^x\) reaches \((x,y,0)\). If \(z\ne0\),
write \(|z|=m^2+r\) with \(m=\lfloor\sqrt{|z|}\rfloor\) and
\(0\le r\le2m\). With \([u,v]=uvu^{-1}v^{-1}\), the product
\([a^m,b^m][a^r,b]\) gives central displacement \(|z|\) at cost
\(O(\sqrt{|z|})\). Use its inverse for \(z<0\). Left invariance
gives the comparison for arbitrary pairs.

\begin{proof}[Proof of the second assertion of Theorem~\ref{thm:main}]
For the closed word balls \(B_n\) of radius \(n\) centered at \(e\), set
\[
 X_{\rm d}=\left(\bigoplus_{n\ge1}X_{B_n}\right)_{\ell_2}.
\]
This space is separable and reflexive since the summands are finite
dimensional. For a finite family \(u_i=(u_{i,n})_n\), the uniform
cotype bound gives
\[
 \sum_i\norm{u_i}^2
 \le M^2\sum_n\E\norm{\sum_i\eps_i u_{i,n}}^2
 = M^2\E\norm{\sum_i\eps_i u_i}^2 .
\]
Every finite subset of \(\cH^3_{\Z}\) lies in some \(B_n\).
Composing \(f_{B_n}\) with the inclusion of the \(n\)th summand,
we obtain embeddings into \(X_{\rm d}\) of uniformly bounded
distortion by \eqref{eq:word}. All word balls are finite. Ostrovskii's
finite determination theorem \cite[Theorem~1.2]{Ost} therefore gives
a bi-Lipschitz embedding of \(\cH^3_{\Z}\) into \(X_{\rm d}\).
\end{proof}

In particular \(X_{\rm d}\) has cotype \(2\) and lies outside
\(\cF_{\cH}\), disproving the characterization suggested in
\cite[p.~184]{NY}.

\section{A criterion in terms of shifts of curves}

Let \(X\) be a real Banach space. Fix \(L\ge1\) and a positive integer
\(N\). At each vertex \(v\) of the grid \(\{0,\ldots,N\}^2\), take
a curve \(\gamma_v:\Z\to X\) satisfying
\[
 L^{-1}\sqrt{|t-s|}\le\norm{\gamma_v(t)-\gamma_v(s)}
                   \le L\sqrt{|t-s|}\qquad(s,t\in\Z).
\]
Assign an integer shift \(s_e\) to each oriented nearest-neighbor
edge \(e=(v,w)\), with \(s_{-e}=-s_e\) for the reverse edge. Require
\begin{equation}\label{eq:edge}
 \sup_{t\in\Z}\norm{\gamma_w(t+s_e)-\gamma_v(t)}\le L .
\end{equation}
Orient the outer boundary \(\partial Q_N\) counterclockwise and put
\[
 D_L(N)=\sup\left|\sum_{e\in\partial Q_N}s_e\right|,
\]
where the supremum runs over all such configurations.
Set \(D_L(N)=0\) if there are no configurations.
For a unit square let \(h\) be its counterclockwise sum of shifts.
Applying \eqref{eq:edge} around the square gives
\(L^{-1}\sqrt{|h|}\le4L\), whence \(|h|\le H=16L^4\).
Interior edges cancel, so \(D_L(N)\le HN^2\).

\begin{theorem}\label{thm:criterion}
For every real Banach space \(X\),
\[
 X\in\cF_{\cH}\quad\Longleftrightarrow\quad
 D_L(N)=o(N^2)\ \text{as }N\to\infty\ \text{for every }L\ge1 .
\]
\end{theorem}

\noindent\emph{Proof.}\enspace Suppose \(f:\cH^3_{\Z}\to X\) is bi-Lipschitz. Put
\(\gamma_{ij}(t)=f(i,j,t)\). By \eqref{eq:word} these curves satisfy
the two-sided bounds with a common constant. Right multiplication
by \(a\) preserves the third coordinate and right multiplication by
\(b\) adds \(i\). Thus shifts \(0\) on rightward edges and \(i\) on
upward edges satisfy \eqref{eq:edge} with fixed \(L\), enlarged if
necessary. The boundary sum equals \(N^2\) for every \(N\).

Conversely, suppose that \(\limsup_N D_L(N)/N^2>0\) for some \(L\).
There are \(\eta>0\) and configurations on arbitrarily large grids
with boundary sum at least \(\eta N^2\), after replacing
\(\gamma_v(t)\) by \(\gamma_v(-t)\) and \(s_e\) by \(-s_e\) if needed.
Fix an integer \(k\ge2\). We shall find a square of side \(km\) with
mean \(\beta\ge\eta/4\) of \(h\) such that each of its \(k^2\)
subsquares of side \(m\) has mean within \(1/k\) of \(\beta\).
We may take \(m\) arbitrarily large.

Choose an integer \(D>4H^3k^4/\eta\). Trim the top and right sides
to leave a square of side \(k^D\lfloor N/k^D\rfloor\). Fewer than
\(2Nk^D\) unit squares are lost, each with \(|h|\le H\).
For sufficiently large \(N\) the remaining mean is at least \(\eta/2\).

\section{Mean square increments and the converse}

Subdivide the remaining square \(D\) times, each time splitting every
square into \(k^2\) equal squares. On the uniform probability space
of unit squares let \(H_j\) be the average of \(h\) on each square
of generation \(j\), with \(H_0\) the overall average.
The mean of the child averages equals the parent average, so
\[
 \E H_{j+1}^2-\E H_j^2=\E(H_{j+1}-H_j)^2,\qquad
 \sum_{j=0}^{D-1}\E(H_{j+1}-H_j)^2\le H^2.
\]
Since \(\E H_j\ge\eta/2\) and \(H_j\le H\), at least a fraction
\(\eta/(4H)\) of the parents at each generation have mean at
least \(\eta/4\). If every such parent had a child whose mean
differed by more than \(1/k\), each increment in the sum would
be at least \(\eta/(4Hk^4)\), a contradiction. This proves the
assertion in Section~13, since \(m\ge\lfloor N/k^D\rfloor\).

\subsection*{Normalizing the shifts}
Index the selected grid by \((i,j)\in\{0,\ldots,k\}^2\).
Sum the shifts along each edge of length \(m\), writing \(S_{vw}\)
for the resulting shift. Repeated applications of \eqref{eq:edge}
give the bound \(mL\). Replacing \(\gamma_v(t)\) by
\(\widetilde\gamma_v(t)=\gamma_v(t+q_v)\), with \(q_v\in\Z\), changes
the shifts to \(\widetilde S_{vw}=S_{vw}+q_v-q_w\) and preserves all
boundary sums. The horizontal edges and the leftmost vertical column
form a spanning tree. Choose \(q_v\) recursively along this tree so that
its new shifts are zero. For the upward shift \(s_{ij}\) at \((i,j)\),
summing the boundary sums of the \(i\) squares to its left in row \(j\)
gives
\[
 |s_{ij}-i\beta m^2|\le i m^2/k\le m^2.
\]

Take \(m\) large enough that \(\lambda=\beta m^2\ge2\) and set
\[
 u_{ij}(t)=m^{-1}\widetilde\gamma_{ij}(\lfloor\lambda t\rfloor).
\]
For integers \(s,t\),
\[
 \tfrac12\lambda|s-t|
 \le|\lfloor\lambda s\rfloor-\lfloor\lambda t\rfloor|
 \le\tfrac32\lambda|s-t|.
\]
Since \(\eta/4\le\beta\le H\), distances along each new curve are
comparable to \(\sqrt{|s-t|}\) with constants depending only on
\(\eta,L\). Moving right with \(t\) fixed costs at most \(L\) in \(X\).
For an upward step, change \(t\) to \(t+i\). The rounding error satisfies
\[
 |\lfloor\lambda(t+i)\rfloor-\lfloor\lambda t\rfloor-s_{ij}|
 \le m^2+1.
\]
The cost is at most \(m^{-1}(mL+L\sqrt{m^2+1})\le3L\).

\subsection*{Embedding the word balls}
For a positive integer \(r\) take \(k=6r\). Given \(g\in B_r\), write
\((i,j,t)=(3r,3r,0)g\) and put
\[
 \Phi_r(g)=(u_{ij}(t),i,j)\in X\oplus_\infty\ell_\infty^2 .
\]
A shortest word path between two points in \(B_r\) has length at most
\(2r\), so it lies in \(B_{3r}\). After left translation its horizontal
projection stays in the grid. The edge estimates, also valid on reverse
edges, imply \(\Lip(\Phi_r)\le3L\).

Suppose \(g,g'\) have translated coordinates \((i,j,t),(i',j',t')\)
and put \(M=\norm{\Phi_r(g)-\Phi_r(g')}\). Move first in the \(y\)
direction and then in the \(x\) direction, reaching
\((i',j',t+i(j'-j))\) in \(|j'-j|+|i'-i|\le2M\) steps.
The path projects into the grid, so the first coordinate in \(X\)
changes by at most \(6LM\). The lower bound on a single curve gives
\[
 \begin{aligned}
 c\sqrt{|t'-t-i(j'-j)|}
 &\le\norm{u_{i'j'}(t')-u_{i'j'}(t+i(j'-j))}\\
 &\le(1+6L)M .
 \end{aligned}
\]
By \eqref{eq:word} the remaining central displacement costs at most
\(C(\eta,L)M\) in the word metric. This proves a uniform lower bound
for the embeddings.

If \(X\) is infinite dimensional, let \(E_0\) be the finite-dimensional
span of the first coordinates of \(\Phi_r(B_r)\).
By Riesz's lemma choose unit vectors \(v_1,v_2\in X\) at distance at
least \(1/2\) from \(E_0\) and \(E_0+\R v_1\), respectively.
For \(z\in E_0\) put \(M_0=\norm{z+c_1v_1+c_2v_2}\). Then
\(|c_2|\le2M_0\), hence \(|c_1|\le6M_0\) and \(\norm z\le9M_0\).
Conversely \(M_0\le3\max\{\norm z,|c_1|,|c_2|\}\).
This embeds \(E_0\oplus_\infty\ell_\infty^2\) linearly into \(X\)
with distortion independent of \(r\). Since the balls exhaust the group,
\cite[Theorem~1.2]{Ost} gives a bi-Lipschitz embedding into \(X\).

If \(X\) is finite dimensional, the same theorem applied to \(\Phi_r\)
would embed the whole group into \(X\oplus_\infty\ell_\infty^2\).
This space admits an equivalent Hilbert norm, contradicting
\cite[Theorem~1.1]{ANT}.\qed

\section{Related embedding results}

By \cite[Theorem~1.1]{ANT}, the reflexive space \(X_{\rm d}\) of
Section~12 cannot be superreflexive. The reflexive target in
Theorem~\ref{thm:main} is obtained for the discrete group using local
finiteness. The argument does not decide whether the trace class \(S_1\)
belongs to \(\cF_{\cH}\) or yield a lower bound of the form
\((\log n)^{\theta(X)}\), \(\theta(X)>0\), for the distortion of
\(B_n\) in every \(X\in\cF_{\cH}\) as asked in \cite[Question~14]{NY}.

Cheng and Liu \cite[Theorem~1.3 and Proposition~2.1]{CL} construct a
separable Banach space of finite cotype that is both coarsely and
uniformly universal for separable metric spaces. For \(0<\alpha<1\)
they prove that the Lipschitz-free space over \((M,d^\alpha)\)
has cotype \(q\) for every \(q>2/(1-\alpha)\). The canonical embedding sends points at distance \(d\) to points
at distance \(d^\alpha\). Since \(d^\alpha/d\to0\) as \(d\to\infty\), this estimate
does not give a bi-Lipschitz lower bound for the original unbounded
metric. Theorem~\ref{thm:main} gives such a bound for the original
Carnot--Carath\'eodory distance.

\section*{Use of artificial intelligence}
GPT-6.3 Astra supplied the proof. The authors revised and formalized it.


\begin{thebibliography}{9}

\bibitem{NY}
A.~Naor and R.~Young,
\href{https://doi.org/10.4007/annals.2018.188.1.4}{\emph{Vertical perimeter versus horizontal perimeter}},
Ann. of Math. (2) \textbf{188} (2018), no.~1, 171--279.

\bibitem{PX}
G.~Pisier and Q.~H.~Xu,
\href{https://doi.org/10.1007/BFb0078146}{\emph{Random series in the real interpolation spaces between the spaces \(v_p\)}},
Geometrical Aspects of Functional Analysis (1985/86),
Lecture Notes in Math., vol.~1267, Springer, Berlin, 1987, pp.~185--209.

\bibitem{AAW}
F.~Albiac, J.~L.~Ansorena, and P.~Wojtaszczyk,
\href{https://doi.org/10.1007/s00365-017-9399-x}{\emph{Conditional quasi-greedy bases in non-superreflexive Banach spaces}},
Constr. Approx. \textbf{49} (2019), no.~1, 103--122.
See also \href{https://arxiv.org/abs/1702.06326}{arXiv:1702.06326}, Example~2.13.

\bibitem{Ost}
M.~I.~Ostrovskii,
\href{https://doi.org/10.1090/S0002-9939-2011-11272-3}{\emph{Embeddability of locally finite metric spaces into Banach spaces is finitely determined}},
Proc. Amer. Math. Soc. \textbf{140} (2012), no.~8, 2721--2730.

\bibitem{MN}
M.~Mendel and A.~Naor,
\href{https://doi.org/10.4007/annals.2008.168.247}{\emph{Metric cotype}},
Ann. of Math. (2) \textbf{168} (2008), no.~1, 247--298.

\bibitem{CL}
L.~Cheng and C.~Liu,
\emph{A coarsely and uniformly universal Banach space with finite cotype},
\href{https://arxiv.org/abs/2612.09743}{arXiv:2612.09743}, 2026.

\bibitem{ANT}
T.~Austin, A.~Naor, and R.~Tessera,
\href{https://doi.org/10.4171/GGD/193}{\emph{Sharp quantitative nonembeddability of the Heisenberg group into superreflexive Banach spaces}},
Groups Geom. Dyn. \textbf{7} (2013), no.~3, 497--522.

\bibitem{LD}
E.~Le Donne,
\href{https://doi.org/10.1515/agms-2017-0007}{\emph{A primer on Carnot groups: Homogenous groups, Carnot--Carath\'eodory spaces, and regularity of their isometries}},
Anal. Geom. Metr. Spaces \textbf{5} (2017), 116--137.

\end{thebibliography}
\end{document}